\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[american]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage[a4paper,textwidth=14cm,vmargin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage[prevent-all]{widows-and-orphans}
\usepackage{needspace}
\usepackage{etoolbox}
\pretocmd{\section}{\needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\needspace{7\baselineskip}}{}{}
\pretocmd{\paragraph}{\needspace{4\baselineskip}}{}{}

\usepackage{tikz,pgfplots}
\pgfplotsset{compat=1.17}
\usetikzlibrary{calc}
\definecolor{futureblue}{HTML}{0072B2}
\tikzset{every picture/.style={line cap=round,line join=round,font=\small},
  outline/.style={line width=0.7pt},
  hidden/.style={line width=0.4pt,densely dashed,black!55},
  future/.style={draw=futureblue,line width=0.9pt,fill=futureblue!18},
  futhid/.style={futureblue,line width=0.5pt,densely dashed},
  pt/.style={circle,fill,inner sep=1.15pt},
  Zpt/.style={rectangle,fill=futureblue,inner sep=1.8pt},
  lim/.style={circle,draw,fill=white,line width=.7pt,inner sep=1.3pt}}
\usepackage[section]{placeins}
\usepackage{enumitem}
\setlist{topsep=4pt plus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\usepackage[hidelinks,pdfusetitle,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{
  pdftitle={Characterizing homogeneous cones by random orders on one interval},
  pdfauthor={Benoit Vignali},
  pdfsubject={52A20; 60C05; 06A06; 52A40},
  pdfkeywords={homogeneous cones, random partial orders, box-spaces, order isomorphisms, Brunn--Minkowski inequality, causal sets, formal verification},
  pdflang={en-US},
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\bott}{\hat 0}
\newcommand{\topp}{\hat 1}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\archivedoi}{10.5281/zenodo.25661483}

\title{Characterizing homogeneous cones\\ by random orders on one interval}
\author{Benoit Vignali\\ Independent researcher, France\\ ORCID: \href{https://orcid.org/0009-0007-3541-4077}{0009-0007-3541-4077}\\ \href{mailto:b.vignali.research@gmail.com}{\texttt{b.vignali.research@gmail.com}}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that homogeneous cones are characterized by one property of the random orders on a single interval. Let $K \subset \R^m$, $m \ge 1$, be a closed convex cone with nonempty interior and containing no line, and write $x<y$ if $y-x$ is in the interior of $K$. Take $n+1$ independent uniform points in an open interval $\{z : x<z<y\}$, and suppose that a designated one lies below all the others. Does the random order of the other $n$ points keep its unconditioned law? Kaneko (2026) proved that it does for every $n$ if $K$ is homogeneous, that is, if the linear automorphisms of $K$ act transitively on its interior, and conjectured the converse. We show that $K$ is homogeneous as soon as this factorization property holds in one interval for infinitely many $n$. If $K$ is not homogeneous, the property fails for every sufficiently large $n$, with a threshold that does not depend on the interval. The proof rests on two results for arbitrary cones. First, if two open intervals, possibly for cones of different dimensions, give the same law for every number of points, then an affine bijection maps one interval onto the other, and its linear part maps one cone onto the other. Second, a bijection between two open intervals that preserves the order in both directions and multiplies the volumes of all subintervals by one constant is affine; no continuity is assumed. For the cone over a square in dimension three, factorization fails for every $n \ge 4$ in every interval, but it holds for $n=2$ in a suitable one. The characterization, the threshold and the two results for arbitrary cones are also proved formally in Lean~4; the example of the cone over a square is not.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 52A20, 60C05; Secondary 06A06, 52A40.\par
\noindent\textit{Keywords.} Homogeneous cones, random partial orders, box-spaces, order isomorphisms, Brunn--Minkowski inequality, causal sets, formal verification.\par}

\section{Introduction}\label{sec:intro}

\subsection{The question}

Choose $n+1$ independent uniform points in the open unit square, and order them by strict increase of both coordinates. Suppose that the first point lies below all the others. Does this change the law of the order of the others? It does not. Given the first point, they are independent and uniform in the rectangle above it and to its right, and a translation followed by a rescaling of the two coordinates maps this rectangle onto the square without changing any comparison. The same holds in Minkowski space for the events between two given events, where a Lorentz transformation and a dilation replace the rescaling. We show that, among the orders defined by convex cones, this property of random orders characterizes the cones with enough symmetries.

Let $K \subset \R^m$, $m \ge 1$, be a closed convex cone with nonempty interior that contains no line. In this paper a \emph{cone} always has these properties. We write
\[
  x < y \ \text{ if } \ y - x \in \interior K, \qquad x \le y \ \text{ if } \ y - x \in K,
\]
and, for $x < y$, we call $I(x,y) = \{z : x < z < y\}$ an \emph{open interval}. For the Lorentz cone, $x<y$ means that $y$ is in the chronological future of $x$, and $I(x,y)$ is called a \emph{causal diamond}. For the orthant, $x<y$ means that every coordinate increases strictly, and the open intervals are boxes.

Take $n$ independent uniform points in $I(x,y)$. The order $<$ induces a random partial order on their labels $1, \dots, n$. Since $\partial K$ has measure zero, $<$ and $\le$ almost surely give the same comparisons between distinct points. We call the sequence of the laws of these random orders, for $n = 1, 2, \dots$, the \emph{law} of $I(x,y)$. In causal set theory, where a spacetime is replaced by a discrete partial order~\cite{BLMS}, such random points in a causal diamond are called a \emph{sprinkling}, here with a fixed number of points. It is then natural to ask which properties of the cone the random order determines.

Partial orders on labels are strict: the order $R$ of the points is the set of pairs $(i,j)$ such that the $i$-th point is $<$ the $j$-th. Fix $e \in \interior K$ and let $P_n$ be the law of the order of $n$ independent uniform points of $I(0,e)$. So the law of $I(0,e)$ is the whole sequence $(P_n)_{n\ge1}$. For a partial order $R$ on $\{1,\dots,n\}$, let $\bott \oplus R$ be the order obtained by adding a new element $\bott$ below all the others. We label $\bott$ by $1$ and shift the other labels; since $P_{n+1}$ is exchangeable, the choice is irrelevant.

\begin{definition}[after Kaneko~{\cite[Definition~1]{Ka}}, who requires it for every $n$]
\emph{Future-side factorization} holds \emph{at rank $n$} if there is a constant $c_n$ such that
\begin{equation}\label{eq:fact}
  P_{n+1}(\bott \oplus R) = c_n P_n(R) \qquad \text{for every partial order $R$ on $\{1,\dots,n\}$.}
\end{equation}
The rank $n$ counts the points other than $\bott$; it is not the rank of a symmetric cone.
\end{definition}

Summing~\eqref{eq:fact} over $R$ shows that $c_n$ is the probability that a designated one of $n+1$ points lies below all the others. So factorization means that, given this event, the order of the others still has the law $P_n$ (Figure~\ref{fig:lowest}). Kaneko proved that this holds at every rank when $K$ is \emph{homogeneous}, that is, when the group $\Aut(K)$ of linear bijections $g$ with $gK = K$ acts transitively on $\interior K$ \cite[Proposition~1]{Ka}. The Lorentz cones, the orthants and the cones of positive semidefinite matrices are homogeneous. Kaneko conjectured the converse.

\begin{conjecture}[Kaneko~{\cite[Conjecture~1]{Ka}}]\label{conj}
If future-side factorization holds at every rank, then $K$ is homogeneous.
\end{conjecture}

\subsection{Results}
We prove Conjecture~\ref{conj}. Infinitely many ranks are enough.

\begin{theorem}[Characterization]\label{thm:main}
For a cone $K$, the following are equivalent:
\begin{enumerate}
\item[(i)] $K$ is homogeneous;
\item[(ii)] future-side factorization holds at every rank $n \ge 1$;
\item[(iii)] future-side factorization holds at infinitely many ranks~$n$.
\end{enumerate}
\end{theorem}

The point $e$ is arbitrary, so conditions (ii) and (iii) do not depend on its choice. If $K$ is not homogeneous, the ranks at which factorization holds are bounded by a number that depends only on~$K$, not on~$e$ (Proposition~\ref{rem:rank}). Rank~$1$ is one of them for every cone. For the cone $t \ge \max(|x|,|y|)$ over a square in $\R^3$ (Figure~\ref{fig:lowest}(c)), factorization fails at every rank $n \ge 4$, but at rank~$2$ it fails for one choice of $e$ and holds for another (Proposition~\ref{prop:square}). So factorization at ranks $1$ and~$2$ does not imply homogeneity.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
\begin{scope}[x=1.75cm,y=1.75cm]
  \draw[outline] (0,0)--(1,1)--(0,2)--(-1,1)--cycle;
  \filldraw[future] (-0.25,0.55)--(0.60,1.40)--(0,2)--(-0.85,1.15)--cycle;
  \node[Zpt,label={[text=futureblue,inner sep=2pt]below:$z$}] at (-0.25,0.55) {};
  \node[pt,label=below:$0$] at (0,0) {}; \node[pt,label=above:$e$] at (0,2) {};
  \node[pt,label={[inner sep=2pt]right:$1$}] at (-0.18,0.92) {};
  \node[pt,label={[inner sep=2pt]right:$2$}] at (-0.02,1.55) {};
  \node[pt,label={[inner sep=2pt]below:$3$}] at (-0.45,1.32) {};
  \node[pt,label={[inner sep=2pt]left:$4$}] at (0.33,1.30) {};
  \node[text=futureblue] at (-0.98,1.62) {$I(z,e)$};
  \node at (0.98,0.42) {$I(0,e)$};
  \node at (0,-0.5) {(a) in the plane: an affine copy};
\end{scope}
\begin{scope}[xshift=6.3cm,yshift=0.75cm,x=0.75cm,y=0.95cm]
  \node[Zpt,label={[text=futureblue]below:$\bott$}] (0) at (0.5,0) {};
  \node[pt,label=left:$1$] (1) at (0,1) {};
  \node[pt,label=left:$3$] (3) at (-0.4,2) {};
  \node[pt,label={[inner sep=2pt]above:$2$}] (2) at (0.4,2) {};
  \node[pt,label=right:$4$] (4) at (1.1,1) {};
  \draw[line width=0.6pt] (0)--(1)--(3) (1)--(2) (0)--(4);
\end{scope}
\node at (6.675,-0.875) {(b) order of the points};
\begin{scope}[yshift=-6.4cm]
\coordinate (a0) at (0.0000,0.0000);
\coordinate (a1) at (0.4789,1.1259);
\coordinate (a2) at (-2.7158,1.7425);
\coordinate (a3) at (2.7158,2.0065);
\coordinate (a4) at (-0.4789,2.6230);
\coordinate (a5) at (0.0000,3.7489);
\fill[black!24] (a0)--(a1)--(a2)--cycle;
\fill[black!34] (a0)--(a3)--(a1)--cycle;
\fill[black!8] (a2)--(a1)--(a5)--cycle;
\fill[black!15] (a1)--(a3)--(a5)--cycle;
\draw[outline] (a0)--(a1);
\draw[outline] (a1)--(a2);
\draw[outline] (a0)--(a2);
\draw[outline] (a3)--(a5);
\draw[outline] (a0)--(a3);
\draw[outline] (a1)--(a3);
\draw[outline] (a2)--(a5);
\draw[outline] (a1)--(a5);
\begin{scope}[shift={(-0.6711,1.2354)},scale=0.6]
\filldraw[draw=futureblue,line width=0.9pt,fill=futureblue,fill opacity=0.30] (0,0)--(-1.3579,0.8712)--(-1.5973,2.1828)--(1.1185,4.1892)--(2.4764,3.3180)--(2.7158,2.0065)--cycle;
\draw[futureblue,line width=0.6pt] (0,0)--(0.2394,0.5629)--(-1.3579,0.8712) (0.2394,0.5629)--(1.5973,1.5662)--(2.7158,2.0065) (1.5973,1.5662)--(1.1185,4.1892);
\end{scope}
\node[pt,label=below:$0$] at (0,0) {}; \node[pt,label=above:$e_0$] at (0.0000,3.7489) {};
\node[Zpt,label={[text=futureblue,inner sep=3pt]below:$z$}] at (-0.6711,1.2354) {};
\node at (1.75,0.62) {$I(0,e_0)$};
\node[text=futureblue] (lab) at (-1.95,3.2) {$I(z,e_0)$};
\draw[futureblue,line width=0.4pt] (lab)--(-1.0,2.55);
\node at (0,-0.875) {(c) cone over a square: $6$ vertices};
\draw[->,futureblue,line width=0.6pt] (2.95,2.75)--node[above,text=black]{$\times\frac53$}(4.05,2.75);
\end{scope}
\begin{scope}[xshift=6.3cm,yshift=-6.4cm]
\coordinate (b0) at (0.0000,0.0000);
\coordinate (b1) at (0.2394,0.5629);
\coordinate (b2) at (-1.3579,0.8712);
\coordinate (b3) at (1.5973,1.5662);
\coordinate (b4) at (-1.5973,2.1828);
\coordinate (b5) at (2.7158,2.0065);
\coordinate (b6) at (-0.4789,2.6230);
\coordinate (b7) at (2.4764,3.3180);
\coordinate (b8) at (0.8790,3.6263);
\coordinate (b9) at (1.1185,4.1892);
\fill[futureblue!24] (b0)--(b1)--(b2)--cycle;
\fill[futureblue!34] (b1)--(b0)--(b5)--(b3)--cycle;
\fill[futureblue!8] (b2)--(b1)--(b3)--(b9)--(b4)--cycle;
\fill[futureblue!15] (b3)--(b5)--(b7)--(b9)--cycle;
\draw[futhid] (b7)--(b8);
\draw[futhid] (b8)--(b9);
\draw[futhid] (b4)--(b6);
\draw[futhid] (b6)--(b8);
\draw[futhid] (b0)--(b6);
\draw[futureblue,line width=0.9pt] (b0)--(b1);
\draw[futureblue,line width=0.9pt] (b1)--(b2);
\draw[futureblue,line width=0.9pt] (b0)--(b2);
\draw[futureblue,line width=0.9pt] (b7)--(b9);
\draw[futureblue,line width=0.9pt] (b0)--(b5);
\draw[futureblue,line width=0.9pt] (b3)--(b5);
\draw[futureblue,line width=0.9pt] (b1)--(b3);
\draw[futureblue,line width=0.9pt] (b4)--(b9);
\draw[futureblue,line width=0.9pt] (b5)--(b7);
\draw[futureblue,line width=0.9pt] (b3)--(b9);
\draw[futureblue,line width=0.9pt] (b2)--(b4);
\node[Zpt,label={[text=futureblue]below:$z$}] at (0,0) {};
\node[pt,label=above:$e_0$] at (1.1185,4.1892) {};
\node at (0.375,-0.875) {(d) $I(z,e_0)$ alone: $10$ vertices};
\end{scope}
\end{tikzpicture}
\caption{Is the region above a lowest point a copy of the whole interval? Given that a designated point is below all the others, and given its position $z$ (blue square), the others are independent and uniform in the blue region. (a)~In $\R^2$, with the cone $t \ge |x|$, an affine bijection that preserves the order in both directions maps $I(0,e)$ onto $I(z,e)$, so the order of the other points keeps its law. (b)~Hasse diagram of the points of~(a), with $z$ denoted by~$\bott$. (c,\,d)~In $\R^3$, with the cone $t \ge \max(|x|,|y|)$ over a square, the closures of $I(0,e_0)$ (gray) and $I(z,e_0)$ (blue, enlarged in~(d)) have $6$ and $10$ vertices, so no affine bijection maps one onto the other, and the argument of~(a) does not apply. This does not show that factorization fails, since the law is also averaged over~$z$. Here $e_0 = (1,0,0)$ and $z = (\frac25,-\frac3{10},0)$ in the coordinates $(t,x,y)$, with $t$ upward. Hidden edges are omitted in~(c) and dashed in~(d).}
\label{fig:lowest}
\end{figure}

The proof uses two results in which no homogeneity is assumed. The first says that the law of an interval determines the interval, and with it the cone, up to an affine bijection.

\begin{theorem}[Reconstruction]\label{thm:law}
Let $K \subset \R^m$ and $K' \subset \R^{m'}$ be cones, and let $I(x,y)$ and $I(x',y')$ be open intervals for the orders of $K$ and~$K'$. If they have the same law, then $m = m'$ and there is an affine bijection $A \colon \R^m \to \R^m$ such that $A(x) = x'$, $A(y) = y'$, $A(I(x,y)) = I(x',y')$ and the linear part $B$ of $A$ satisfies $BK = K'$.
\end{theorem}

In particular, only the linear images of a Lorentz cone have intervals with the law of a causal diamond. Desai~\cite[Theorem~1.1]{De} proved that a causal diamond is recognized from finitely many points: among all exchangeable random orders on $\{1,2,\dots\}$, its law is determined by the law for $7$, $19$ and $15$ points in spacetime dimensions $2$, $3$ and $4$. With Theorem~\ref{thm:law}, the orders of $19$ points are thus enough to recognize the Lorentz cone of $\R^3$, up to a linear bijection, among all cones of all dimensions. The map $A$ need not be unique, because $K$ may have nontrivial automorphisms that fix $y-x$.

The second is a rigidity theorem for order isomorphisms.

\begin{theorem}[Affine rigidity]\label{thm:rigid}
Let $I(x,y)$ and $I(x',y')$ be open intervals for the orders of two cones $K \subset \R^m$ and $K' \subset \R^{m'}$. Let $\varphi \colon I(x,y) \to I(x',y')$ be a bijection such that, for all $p, q \in I(x,y)$,
\begin{equation}\label{eq:iso}
  p < q \iff \varphi(p) < \varphi(q),
\end{equation}
and such that, for some constant $\kappa > 0$,
\begin{equation}\label{eq:vol}
  \vol I(\varphi(p), \varphi(q)) = \kappa \vol I(p,q) \qquad \text{whenever } p < q .
\end{equation}
Then $m = m'$, and $\varphi$ is the restriction of an affine bijection $A$ as in Theorem~\ref{thm:law}.
\end{theorem}

No continuity is assumed. The same conclusion holds if $\varphi$ preserves $\le$ in both directions and multiplies by $\kappa$ the volume of $[p,q] = \{z : p \le z \le q\}$ for all $p \le q$. Indeed, for $p \le q$ we have $p<q$ if and only if $\vol\,[p,q]>0$: if $q-p \in \partial K$, then $[p,q]$ lies in a supporting hyperplane of $p+K$. So such a map satisfies~\eqref{eq:iso} and~\eqref{eq:vol}. The order alone is not enough: if $f$ and $g$ are increasing bijections of $(0,1)$, then $(s,t) \mapsto (f(s),g(t))$ is an order isomorphism of the open unit square, and in general it is not affine.

Theorem~\ref{thm:law} has the following consequence.

\begin{corollary}\label{cor:hom}
A cone is homogeneous if and only if all its open intervals have the same law.
\end{corollary}

\subsection{Idea of the proof}
Let $\mu$ be the uniform law on $I(0,e)$. For $z \in I(0,e)$, let $v(z) = \mu(I(z,e))$ be the probability that a point falls above $z$. In~\eqref{eq:fact}, condition on the position $z$ of the point $\bott$. The other points are all above $z$ with probability $v(z)^n$, and they are then uniform in $I(z,e)$. So factorization says that $P_n$ is a mixture of the laws of $n$ points in the intervals $I(z,e)$, where $z$ is chosen with density proportional to $v(z)^n$.

Fix an order $R$ on $k$ labels and a rank $n \ge 2k$ at which factorization holds. Let $p(z)$ be the probability that $k$ points of $I(z,e)$ have the order $R$. Look at two disjoint groups of $k$ labels. Under $P_n$ they are independent, so each has the order $R$ with probability $P_k(R)$, and both have it with probability $P_k(R)^2$. In the mixture, these two probabilities are the weighted means of $p(z)$ and of $p(z)^2$. So the weighted variance of $p(z)$ is zero, and $p(z) = P_k(R)$ for almost every $z$ and, by continuity, for every~$z$. Since the ranks $n$ are unbounded, this holds for all $k$ and~$R$. Hence \emph{all the intervals $I(z,e)$ have the same law as $I(0,e)$}, and Theorem~\ref{thm:law} gives an automorphism of $K$ that maps $e$ to $e-z$. The vectors $e-z$ fill $I(0,e)$, and with the dilations we reach every point of $\interior K$. So $K$ is homogeneous.

For Theorem~\ref{thm:rigid}, the idea is to measure an interval $I(p,q)$ by $L(q-p) = (\vol I(p,q))^{1/m}$. By the Brunn--Minkowski inequality, $L$ satisfies a reversed triangle inequality, like proper time in Minkowski space, and equality holds only along straight lines. Consequently, if a point $r$ of $I(p,q)$ is chosen so that the smaller of the volumes of $I(p,r)$ and $I(r,q)$ is as large as possible, then this volume is $2^{-m}$ times that of $I(p,q)$. So the dimension can be read off the volumes, $m = m'$, and $\varphi$ preserves $L$ up to a constant factor. The equality case then shows that $\varphi$ maps every segment from $p$ to $q$ with $p<q$ affinely onto a segment of the same kind. Two identities between midpoints extend this to all directions.

Theorem~\ref{thm:law} reduces to Theorem~\ref{thm:rigid}. Since the laws are equal, we can choose in the two intervals two dense, equidistributed sequences with the same order relations. This matches two countable sets. To match the other points, we describe a point by its past, that is, by the indices of the points of the sequence that lie below it. Every point of one interval has the same past as exactly one point of the other. This defines an order isomorphism~$\varphi$, and the frequencies of the sequences in the subintervals give~\eqref{eq:vol}.

\subsection{Related work}
Kaneko~\cite[p.~12]{Ka} outlined a strategy for the conjecture and named two missing steps: to pass from equality of laws to an isomorphism, and to prove that ``a measure-preserving order isomorphism between cone intervals is affine''. We follow this strategy. Section~\ref{sec:law} supplies the first step and Theorem~\ref{thm:rigid} the second. The first step uses the argument that Vershik found for metric spaces with a measure (see Gromov~\cite[pp.~122--123]{Gr} and Vershik~\cite[Theorem~4]{Ve}) and that Braun and S\"amann~\cite[Section~3]{BS} adapted to Lorentzian metric spaces and Braun~\cite[Section~3]{Br} to spacetimes: one matches two typical sequences with the same relations. Here the extension to the whole interval goes through the pasts of points. A variance computation replaces the Weierstrass and extremality arguments of Kaneko's outline.

Two other theorems recover a space from the laws of its random orders, the first one only up to null sets. In Janson's theory of poset limits \cite[Theorem~7.1]{Ja}, two almost twin-free kernels on Borel probability spaces that define the same exchangeable random order are related by a measure-preserving bijection between sets of full measure that preserves the kernel almost everywhere. This applies to our intervals. Indeed, if $p \not\le q$, then the points close to $p$ are not $\le q$, and those of them that are $<p$ form a set of positive measure, so two distinct points never have almost the same past. But Theorem~\ref{thm:rigid} needs a bijection that preserves the order for all pairs of points. For Lorentzian manifolds, Braun~\cite[Theorem~1.4]{Br} proved that two causally continuous, future chronocomplete spacetimes of the same finite volume and of the same dimension $d \ge 3$ are isometric if their random orders have the same laws. In these dimensions, chronological isomorphisms between distinguishing spacetimes are conformal, by theorems of Hawking, King, McCarthy and Malament (see \cite[Theorem~1.1]{Br}), and this is what makes a volume condition sufficient there. Our cones are arbitrary, so no such theorem is available, and the function $L$ above takes its place.

Order isomorphisms, for $\le$ or~$<$, between cones, or between sets that contain all upper bounds of their elements, are affine under conditions on the extreme rays, without any assumption on the volume; see Alexandrov~\cite{Al}, Zeeman~\cite{Ze}, Rothaus~\cite{Ro}, Noll and Sch\"affer~\cite{NS}, Artstein-Avidan and Slomka~\cite{AS} and Lemmens, van Gaans and van Imhoff~\cite{LGI}, whose introduction reviews the subject. On bounded intervals the situation is different, because there are order isomorphisms that are not affine, for instance on intervals of positive definite matrices; see Mori~\cite{Mo}, Roelands and Wortel~\cite{RW} and \v{S}emrl~\cite{Se}. So Theorem~\ref{thm:rigid} needs a hypothesis such as~\eqref{eq:vol}.

Bollob\'as and Brightwell~\cite{BB} introduced \emph{box-spaces}: partially ordered probability spaces with a least and a greatest element, not reduced to a trivial order, in which any two intervals of positive measure are isomorphic up to a scale factor. If $K$ is homogeneous and $x<y$, the closed interval $[x,y]$, with the order $\le$ and the uniform law, is an example; Kaneko \cite[Definition~2, Proposition~1]{Ka} uses a version without the condition on the end points. Bollob\'as and Brightwell write that ``ideally, one would like to classify all finite-dimensional reduced box-spaces'' \cite[p.~65]{BB}. If $K$ is not homogeneous, no such interval is a box-space. Indeed, if $[x,y]$ is a box-space, then all its subintervals of positive measure have the same law, and up to translations and dilations they are all the intervals $[p,q]$ with $p<q$. So the cone is homogeneous, by Corollary~\ref{cor:hom}. This says nothing about box-spaces that do not come from cones. Bollob\'as and Brightwell also attach a dimension to every box-space, by a family of identities; the analogue of one of them, for all cones, is proved and used in Section~\ref{sec:rigid}. Their Corollary~3 is a reversed triangle inequality for the $d$th root of the measure of intervals in every box-space of finite dimension~$d$. It is parallel to Lemma~\ref{lem:clock} below, which holds for every cone and whose equality case is what we need.

Homogeneity has also been tested by a single numerical function. Gigena~\cite[p.~216]{Gi} asked whether a cone is homogeneous if its volume ratio function, an invariant built from the volumes of the truncated cones, is constant on each level hypersurface of this volume. The answer is yes if the boundary of a bounded cross-section of the cone is of class~$C^2$ \cite[p.~222]{Gi}. Here the data are the laws of random orders, and no regularity is assumed.

\subsection{Formal verification}
Theorems~\ref{thm:main}, \ref{thm:law} and~\ref{thm:rigid}, Corollary~\ref{cor:hom}, Remark~\ref{rem:past} and Proposition~\ref{rem:rank} have been proved in the Lean~4 proof assistant, with the libraries Mathlib and \href{https://github.com/TauCetiProject/TauCeti}{Tau Ceti}; the latter contains the equality case of the Brunn--Minkowski inequality. The formal proof follows Sections~\ref{sec:clock} to~\ref{sec:main}, except that the continuity argument of Section~\ref{sec:main} is replaced by a monotonicity argument. The example of Section~\ref{sec:square} is not formalized. The archive, at \href{https://doi.org/\archivedoi}{doi:\archivedoi}, contains the Lean files and the program used in Section~\ref{sec:square}, and it lists the versions of the libraries and the names of the formal statements.

\subsection{Organization}
Section~\ref{sec:clock} introduces the function $L$, which we call the clock. Sections~\ref{sec:rigid}, \ref{sec:law} and~\ref{sec:main} prove Theorems~\ref{thm:rigid}, \ref{thm:law} and~\ref{thm:main}, in this order. Section~\ref{sec:square} treats the cone over a square, and Section~\ref{sec:questions} states two open questions.

\section{The clock}\label{sec:clock}

Since $\interior K + K \subset \interior K$, the relations $u < v \le w$ and $u \le v < w$ both imply $u < w$. For $x<y$, the interval $I(x,y)$ is open, convex and nonempty, and it is bounded because $K$ contains no line. Its closure is the compact set $[x,y] = \{z : x \le z \le y\}$, and its boundary has measure zero. The set $\{(x,y) : x<y\}$ is open and $\{(x,y) : x \le y\}$ is closed.

For $z \in \interior K$ let
\[
  V(z) = \vol I(0,z) = \vol\, [0,z] \qquad\text{and}\qquad L(z) = V(z)^{1/m} .
\]
By translation, $\vol I(p,q) = V(q-p)$ for $p<q$. We call $L$ the \emph{clock} of~$K$.

\begin{lemma}\label{lem:clock}
The clock is continuous, positive and homogeneous of degree~$1$. For all $z, w \in \interior K$, the following inequality holds, with equality if and only if $w = \lambda z$ for some $\lambda > 0$:
\begin{equation}\label{eq:clock}
  L(z+w) \ge L(z) + L(w).
\end{equation}
\end{lemma}

\begin{proof}
Homogeneity follows from $[0,\lambda z] = \lambda [0,z]$ for $\lambda>0$. Since $[0,z] + [0,w] \subset [0,z+w]$, the Brunn--Minkowski inequality gives
\[
  L(z+w) \ge \bigl(\vol([0,z]+[0,w])\bigr)^{1/m} \ge L(z) + L(w).
\]
A homogeneous function that satisfies~\eqref{eq:clock} is concave, hence continuous on the open convex set $\interior K$. If equality holds in~\eqref{eq:clock}, then it holds in the Brunn--Minkowski inequality for two convex bodies with nonempty interior. So they are homothetic \cite[Theorem~7.1.1]{Sc}: $[0,w] = \lambda [0,z] + b$ with $\lambda>0$. A homothety with positive ratio preserves $\le$. It therefore maps the least element $0$ of $[0,z]$ to the least element $0$ of $[0,w]$, so $b = 0$, and the greatest element $z$ to the greatest element~$w$, so $w = \lambda z$. The converse follows from homogeneity.
\end{proof}

\section{Order isomorphisms that respect volume are affine}\label{sec:rigid}

In this section we prove Theorem~\ref{thm:rigid}. Let $I = I(x,y)$ and $I' = I(x',y')$, and let $V'$ and $L'$ be the functions of Section~\ref{sec:clock} for the cone $K'$.

\paragraph{Step 1: the dimension, and the clock up to scale.}
Let $p<q$ in~$I$. Then $I(p,q) \subset I$, and by~\eqref{eq:iso} the map $\varphi$ sends $I(p,q)$ onto $I(\varphi(p),\varphi(q))$. By~\eqref{eq:vol},
\begin{equation}\label{eq:Vpres}
  V'(\varphi(q)-\varphi(p)) = \kappa V(q-p) .
\end{equation}
For $r \in I(p,q)$, Lemma~\ref{lem:clock} gives $L(r-p) + L(q-r) \le L(q-p)$, so the smaller of the two terms is at most $\frac12 L(q-p)$. Equality holds at the midpoint. Hence
\[
  \max_{r \in I(p,q)} \min\{V(r-p), V(q-r)\} = 2^{-m}\, V(q-p) .
\]
By~\eqref{eq:Vpres}, $\varphi$ multiplies both sides by $\kappa$, so the same identity holds for $\varphi(p)$, $\varphi(q)$ and $V'$ with the factor $2^{-m}$. It also holds there with $2^{-m'}$. Therefore $m = m'$, and
\begin{equation}\label{eq:Lpres}
  L'(\varphi(q)-\varphi(p)) = \kappa^{1/m} L(q-p) \qquad (p<q \text{ in } I).
\end{equation}
In a box-space, the identity for the maximum, with a supremum, characterizes the dimension; see~\cite[Theorem~1]{BB} with $n=2$.

\paragraph{Step 2: \texorpdfstring{$\varphi$}{phi} is affine along increasing segments.}
Let $p<q$ in $I$, let $0<s<1$ and $r = p + s(q-p)$. Then $p<r<q$ and $L(r-p)+L(q-r) = L(q-p)$. By~\eqref{eq:Lpres},
\[
  L'(\varphi(r)-\varphi(p)) + L'(\varphi(q)-\varphi(r)) = L'(\varphi(q)-\varphi(p)) .
\]
By the equality case of Lemma~\ref{lem:clock}, $\varphi(r)-\varphi(p)$ and $\varphi(q)-\varphi(r)$ are positive multiples of each other, hence of $\varphi(q)-\varphi(p)$. Since $L'(\varphi(r)-\varphi(p)) = s L'(\varphi(q)-\varphi(p))$, we get
\begin{equation}\label{eq:seg}
  \varphi\bigl(p + s(q-p)\bigr) = \varphi(p) + s\bigl(\varphi(q)-\varphi(p)\bigr) \qquad (p<q \text{ in } I,\ 0 \le s \le 1).
\end{equation}

\paragraph{Step 3: \texorpdfstring{$\varphi$}{phi} is affine.}
The difficulty is that~\eqref{eq:seg} applies only to segments with comparable end points, and $a+u$ and $a+v$ need not be comparable when $u,v \in \interior K$. We obtain additivity from two midpoints on increasing segments.

Fix $a \in I$, and let $\psi(u) = \varphi(a+u) - \varphi(a)$ for $u \in \interior K$ with $a + u \in I$. By~\eqref{eq:seg} with $p = a$, $\psi(su) = s\psi(u)$ for $0<s\le1$. We claim that
\begin{equation}\label{eq:add}
  \psi(u+v) = \psi(u) + \psi(v) \qquad \text{if } u,v \in \interior K \text{ and } a + 2u + 2v \in I .
\end{equation}
The points $a+u$, $a+v$, $a+u+v$ and $a+2u+v$ are in~$I$. The point $u + \frac12 v$ is the midpoint of the segment from $u$ to $u+v$, and it is half of $2u+v$. Hence
\[
  \tfrac12 \psi(2u+v) = \psi\bigl(u+\tfrac12 v\bigr) = \tfrac12\bigl(\psi(u)+\psi(u+v)\bigr).
\]
The point $u+v$ is the midpoint of the segment from $v$ to $2u+v$. Hence
\[
  2\psi(u+v) = \psi(v) + \psi(2u+v) = \psi(v) + \psi(u) + \psi(u+v),
\]
which proves~\eqref{eq:add}.

We first extend $\psi$ to $\interior K$. For $u \in \interior K$, take $t>0$ so small that $a+tu \in I$, and let $\Psi(u) = t^{-1}\psi(tu)$. Since $\psi(su) = s\psi(u)$ for $0<s\le1$, this does not depend on~$t$, and $\Psi$ is positively homogeneous. For $u,v \in \interior K$, take $t$ so small that $a+2tu+2tv \in I$. Then~\eqref{eq:add} for $tu$ and $tv$ gives $\Psi(u+v) = \Psi(u)+\Psi(v)$.

We now extend $\Psi$ to $\R^m$. Let $w \in \interior K$. Every $c \in \R^m$ is the difference of $sw+c$ and $sw$, which are in $\interior K$ for large $s$. If $u-v = u'-v'$ with $u,v,u',v' \in \interior K$, then $u+v' = u'+v$, so $\Psi(u)-\Psi(v) = \Psi(u')-\Psi(v')$. Hence $B(u-v) = \Psi(u)-\Psi(v)$ defines an additive map $B \colon \R^m \to \R^m$. It is positively homogeneous, like $\Psi$, and $B(-c) = -B(c)$, so it is linear. With $A(q) = \varphi(a) + B(q-a)$, we have $\varphi = A$ at all points $q \in I$ with $q>a$.

Now let $p \in I$ be arbitrary. A point $q$ of the segment from $x$ to $y$ that is close enough to $y$ satisfies $q > a$ and $q>p$. The points of the segment from $p$ to $q$ that are close to $q$ are also above~$a$, so $\varphi$ and $A$ coincide at these points. Both maps are affine on this segment, by~\eqref{eq:seg} for~$\varphi$, so $\varphi(p) = A(p)$.

\paragraph{Step 4: cones and end points.}
Let $p \in I$ and $v \in \R^m$. For small $t>0$ we have $p+tv \in I$ and $\varphi(p+tv) - \varphi(p) = tBv$. By~\eqref{eq:iso}, $v \in \interior K$ if and only if $Bv \in \interior K'$. If $Bv = 0$, then $\varphi(p+tv) = \varphi(p)$, so $v = 0$. Thus $B$ is bijective, $B(\interior K) = \interior K'$ and, taking closures, $BK = K'$. Finally, $A$ maps the closure $[x,y]$ of $I$ onto the closure $[x',y']$ of $I'$ and preserves $\le$. So it maps the least element $x$ to $x'$ and the greatest element $y$ to~$y'$. This proves Theorem~\ref{thm:rigid}. \qed

\begin{remark}
The intervals must be open. On the closed square $[0,1]^2$ with the strict order $<$ of the quadrant, the map that exchanges the corners $(0,1)$ and $(1,0)$ and fixes all other points preserves $<$ and the measure, because these corners are not comparable, for~$<$, with any point of the square. It is not affine. The volume condition also matters: in dimension one, every increasing bijection satisfies~\eqref{eq:iso}.
\end{remark}

\section{The law of an interval determines the interval}\label{sec:law}

In this section we prove Theorem~\ref{thm:law}. Step~1 follows the argument of Vershik, Braun and S\"amann mentioned in the introduction. Let $I = I(x,y)$ and $I' = I(x',y')$, with uniform laws $\nu$ and $\nu'$. We construct a bijection $\varphi \colon I \to I'$ that satisfies the assumptions of Theorem~\ref{thm:rigid}.

\paragraph{Step 1: two sequences with the same relations.}
Let $(X_i)_{i\ge1}$ be independent with law $\nu$, and let $(X'_i)_{i\ge1}$ be independent with law~$\nu'$. By assumption, the random matrices $(\ind[X_i<X_j])_{i,j}$ and $(\ind[X'_i<X'_j])_{i,j}$ have the same finite-dimensional laws. So they have the same law, which we call~$\Lambda$. Almost surely, the sequence $(X_i)$ is dense in $I$ and its empirical measures converge weakly to~$\nu$. The boundary of every open interval has measure zero. So, on this single event of weak convergence, for all $p<q$ in $I$ the proportion of the indices $i \le n$ with $p<X_i<q$ tends to $\nu(I(p,q))$. The same holds for $(X'_i)$.

We now look for one matrix that is realized by a typical sequence in each of the two intervals. For this, we condition each sequence on its matrix. This is possible because the spaces of sequences and of matrices are standard Borel, so the law of $(X_i)$ can be disintegrated with respect to its matrix. For $\Lambda$-almost every matrix $M$, the conditional law is carried by the sequences whose matrix is $M$ and that have the almost sure properties above. The same holds for $(X'_i)$, with the same~$\Lambda$. So there are a matrix $M$ and two sequences $(x_i)$ in $I$ and $(x'_i)$ in $I'$, both with these properties, such that
\begin{equation}\label{eq:match}
  x_i < x_j \iff x'_i < x'_j \qquad \text{for all } i,j .
\end{equation}

\paragraph{Step 2: points with the same past.}
A point is determined by the points of the sequence that lie below it, and this lets us match the points outside the two sequences. For $p \in I$ and $r \in I'$, write $p \sim r$ if they have the same past in this sense, that is, if for every $i$, $x_i < p$ is equivalent to $x'_i<r$. By~\eqref{eq:match}, $x_j \sim x'_j$ for all $j$. We use the following fact, and its analogue in~$I$:
\begin{equation}\label{eq:past}
  \text{if } r,r' \in I' \text{ and } x'_i<r' \text{ for every $i$ with } x'_i<r, \text{ then } r \le r' .
\end{equation}
Indeed, by density $r$ is a limit of points $x'_i<r$. These satisfy $x'_i<r'$, and $\le$ is closed. In particular, for each $p\in I$ there is at most one $r \in I'$ with $p \sim r$.

Such an $r$ exists. Choose indices $i_n$ with $x_{i_n} \to p$, and $b$, $c$ with $x_b<p<x_c$. For large $n$ we have $x_b<x_{i_n}<x_c$, so $x'_{i_n}$ lies in the compact set $[x'_b,x'_c] \subset I'$. After passing to a subsequence, $x'_{i_n}$ converges to a point $r \in [x'_b,x'_c]$. In the limit a relation $<$ only gives $\le$, so we insert a point of the sequence in between. If $x_i<p$, then by density $x_i<x_j<p$ for some $j$. For large $n$ we get $x_j<x_{i_n}$ and $x'_j<x'_{i_n}$, so $x'_i<x'_j\le r$. Conversely, if $x'_i<r$, then $x'_i<x'_j<r$ for some $j$. For large $n$ we get $x'_j<x'_{i_n}$ and $x_j<x_{i_n}$, so $x_i<x_j\le p$. Hence $p \sim r$.

\paragraph{Step 3: the isomorphism.}
Let $\varphi(p)$ be the unique $r \in I'$ with $p \sim r$. By symmetry, every $r \in I'$ has a unique partner in $I$, so $\varphi$ is a bijection from $I$ to $I'$, and $\varphi(x_i) = x'_i$. Let $p<q$ in $I$, and choose $i$ with $p<x_i<q$. If $x'_j<\varphi(p)$, then $x_j<p<x_i$, so $x'_j<x'_i$. By~\eqref{eq:past}, $\varphi(p) \le x'_i$. Also $x'_i<\varphi(q)$, because $x_i<q$. So $\varphi(p)<\varphi(q)$. By symmetry, $\varphi$ satisfies~\eqref{eq:iso}.

Finally, $p<x_i<q$ is equivalent to $\varphi(p)<x'_i<\varphi(q)$. The two sequences therefore visit $I(p,q)$ and $I(\varphi(p),\varphi(q))$ at the same times, and the limits of the proportions give $\nu(I(p,q)) = \nu'(I(\varphi(p),\varphi(q)))$. This is~\eqref{eq:vol} with $\kappa = \vol I'/\vol I$, and Theorem~\ref{thm:rigid} applies. \qed

\section{Factorization and homogeneity}\label{sec:main}

In this section we prove Theorem~\ref{thm:main} and Corollary~\ref{cor:hom}. Let $\mu$ be the uniform law on $I(0,e)$. For $z \in I(0,e)$ let $v(z) = \mu(I(z,e))>0$, and let $\ell_z(R)$ be the probability that $k$ independent uniform points of $I(z,e)$ have the order $R$, where $R$ is a partial order on $\{1,\dots,k\}$. Let $Z, X_1, \dots, X_n$ be independent with law $\mu$, where $Z$ is the point labeled $\bott$. Given $Z = z$, the points $X_1,\dots,X_n$ are all above $z$ with probability $v(z)^n$. Given this event as well, they are independent and uniform in $I(z,e)$. Hence
\begin{equation}\label{eq:cond}
  P_{n+1}(\bott\oplus R) = \EE\bigl[v(Z)^n\, \ell_Z(R)\bigr] \qquad \text{for every order $R$ on } \{1,\dots,n\} .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{(i) implies (ii)} (Kaneko). For $z \in I(0,e)$ choose $g \in \Aut(K)$ with $ge = e-z$. The map $u \mapsto z + gu$ sends $I(0,e)$ onto $I(z,e)$, preserves $<$ in both directions and multiplies the volume by a constant. So $I(z,e)$ and $I(0,e)$ have the same law, and~\eqref{eq:cond} gives~\eqref{eq:fact} with $c_n = \EE[v(Z)^n]$.

\emph{(ii) implies (iii)} is clear.

\emph{(iii) implies (i).} We first show that all the intervals $I(z,e)$, $z\in I(0,e)$, have the same law. Let $R$ be a partial order on $\{1,\dots,k\}$ and write $P = P_k(R)$. Let $n \ge 2k$ be a rank at which factorization holds. By~\eqref{eq:cond}, $\EE[v(Z)^n\ell_Z(S)] = c_nP_n(S)$ for every partial order $S$ on $\{1,\dots,n\}$. Consider the two blocks of labels $\{1,\dots,k\}$ and $\{k+1,\dots,2k\}$, the second one relabeled by $i \mapsto i-k$. We sum this identity over all~$S$, then over the $S$ that induce $R$ on the first block, and then over the $S$ that induce $R$ on both blocks. Under $P_n$ the two blocks are independent. They are also independent for $n$ points of $I(z,e)$ with $z$ fixed. So we get
\[
  \EE[v(Z)^n] = c_n, \qquad \EE[v(Z)^n\ell_Z(R)] = c_nP, \qquad \EE[v(Z)^n\ell_Z(R)^2] = c_nP^2 .
\]
Therefore $\EE\bigl[v(Z)^n(\ell_Z(R)-P)^2\bigr] = c_n(P^2 - 2P^2 + P^2) = 0$. Since $v>0$, we have $\ell_z(R) = P_k(R)$ for almost every $z \in I(0,e)$. The function $z\mapsto\ell_z(R)$ is continuous on $I(0,e)$. Indeed,
\[
  \ell_z(R) = v(z)^{-k} \int \ind[z<x_i \text{ for all } i]\; \ind[(x_1,\dots,x_k) \text{ has the order } R] \dd\mu^k ,
\]
and both $v$ and the integral are continuous by dominated convergence, because $z + \partial K$ has measure zero. So $\ell_z(R) = P_k(R)$ for every $z \in I(0,e)$, and this holds for all $k$ and~$R$.

Now let $z \in I(0,e)$. The interval $I(0,e-z)$ is a translate of $I(z,e)$, so it has the same law as $I(0,e)$. Theorem~\ref{thm:law} with $K' = K$ gives an affine map that fixes $0$, maps $e$ to $e-z$ and whose linear part preserves~$K$. So $e - z \in \Aut(K)e$. When $z$ runs through $I(0,e)$, so does $e-z$. Hence $I(0,e) \subset \Aut(K)e$. For every $w \in \interior K$ we have $tw \in I(0,e)$ for small $t>0$, and multiplication by $t^{-1}$ is in $\Aut(K)$. Thus $\interior K = \Aut(K)e$, and $K$ is homogeneous.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:hom}]
Let $K$ be homogeneous, and let $x<y$ and $x'<y'$. Choose $g \in \Aut(K)$ with $g(y-x) = y'-x'$. The map $u \mapsto x'+g(u-x)$ sends $I(x,y)$ onto $I(x',y')$, preserves the order and multiplies the volume by a constant, so the two laws coincide. Conversely, if all laws coincide and $z,w \in \interior K$, then Theorem~\ref{thm:law} applied to $I(0,z)$ and $I(0,w)$ gives $g\in\Aut(K)$ with $gz = w$.
\end{proof}

\begin{remark}\label{rem:past}
\emph{Past-side factorization} is defined in the same way with an element $\topp$ above all the others. The map $u \mapsto e-u$ preserves $\mu$ and reverses the order. So the two factorizations are equivalent, as noted in~\cite[Section~2.3]{Ka}, in fact rank by rank, and Theorem~\ref{thm:main} also holds for the past side.
\end{remark}

\begin{proposition}\label{rem:rank}
If a cone $K$ is not homogeneous, then there is an integer $k$, depending only on $K$, such that factorization fails at every rank $n \ge 2k$, for every $e \in \interior K$. One can take any $k$ for which the random order of $k$ points does not have the same law in all open intervals.
\end{proposition}

\begin{proof}
Such a $k$ exists by Corollary~\ref{cor:hom}. Suppose that factorization holds at one rank $n \ge 2k$, for one point $e$. The proof that (iii) implies (i) uses one rank at a time, and it gives $\ell_z(R) = P_k(R)$ for all $z \in I(0,e)$ and all orders $R$ on $\{1,\dots,k\}$. Every open interval $I(x,y)$ is mapped to such an interval by a translation and a dilation: for $t>0$ so small that $t(y-x)<e$, take $z = e-t(y-x)$. So the random order of $k$ points has the same law in all open intervals, a contradiction.
\end{proof}

\section{The cone over a square}\label{sec:square}

For two points, the random order is described by the probability that they are comparable. Its dependence on the cone and on $e$ is studied in~\cite{TI}: in each fixed dimension $m \ge 2$, the Lorentz cone is, up to linear bijections, the only cone that minimizes the supremum of this probability over $e \in \interior K$ \cite[Theorem~2.5]{TI}. For the cone over a square, this probability varies with $e$, and this is enough to exclude factorization at all large ranks.

Let $K = \{(t,x,y) : t \ge \max(\lvert x\rvert,\lvert y\rvert)\} \subset \R^3$. This is the case $p=\infty$ of \cite[Table~1]{Ka}, where Kaneko observed by simulation that factorization fails. We study it exactly, as $e$ moves from the axis toward a face of the cone. Let $e_d = (1,d,0)$, for $0 \le d < 1$.

\begin{proposition}\label{prop:square}
Let $K$ be the cone over a square.
\begin{enumerate}
\item[(a)] Factorization fails at every rank $n \ge 4$, for every $e \in \interior K$.
\item[(b)] For $e = e_d$ with $0 \le d < 1$, factorization holds at rank~$2$ for exactly one value of~$d$, which is $d = 0.51990\ldots$ In particular, it fails at rank~$2$ for $e = e_0$.
\end{enumerate}
\end{proposition}

So $K$ is not homogeneous, and ``infinitely many ranks'' cannot be replaced by ``rank~$2$'' in Theorem~\ref{thm:main}.

For~(a), by Proposition~\ref{rem:rank} with $k=2$, it is enough that the law of two points varies with the interval (Figure~\ref{fig:defect}(a)). For~(b), we test rank~$2$ itself (Figure~\ref{fig:defect}(b)). Let $V(z) = \vol I(0,z)$ for $z \in \interior K$. Let $Z$ be uniform in $I(0,e_d)$, and let $v_-(z) = V(z)/V(e_d)$ and $v_+(z) = V(e_d-z)/V(e_d)$ be the normalized volumes of $I(0,z)$ and $I(z,e_d)$. Let $R$ be the order $1<2$. Then $P_2(R) = \EE[v_+(Z)]$, and conditioning on the middle point of a chain of three gives $P_3(\bott\oplus R) = \EE[v_-(Z)v_+(Z)]$. By~\eqref{eq:cond}, summed over all orders, the constant in~\eqref{eq:fact} can only be $c_2 = \EE[v_+(Z)^2]$. Define the \emph{defect}
\begin{equation}\label{eq:defect}
  \Delta(d) = P_3(\bott\oplus R) - c_2P_2(R) = \EE[v_-(Z)v_+(Z)] - \EE[v_+(Z)^2]\,\EE[v_+(Z)] .
\end{equation}
The order $2<1$ gives the same defect. The three defects have sum zero, so the one of the antichain is $-2\Delta(d)$. Hence factorization holds at rank~$2$ if and only if $\Delta(d) = 0$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
\pgfmathdeclarefunction{Etwo}{1}{\pgfmathparse{9*(2+4*#1+#1^2-2*#1^3)/(40*(2+2*#1-#1^2)^2)}}
\pgfmathdeclarefunction{QQ}{1}{\pgfmathparse{38+#1*(266+#1*(221+#1*(-709+#1*(-1453+#1*(-895+#1*(53+#1*(254+20*#1)))))))}}
\pgfmathdeclarefunction{Defect}{1}{\pgfmathparse{100000*(1-#1)^2*QQ(#1)/(16800*(2+2*#1-#1^2)^5)}}
\pgfplotsset{squarecone/.style={width=4.3cm,height=4.0cm,scale only axis,
  xmin=0,xmax=1,xlabel={$d$, where $e_d=(1,d,0)$},
  xtick={0,.25,.5,.75,1},xticklabels={$0$,$0.25$,$0.5$,$0.75$,$1$},
  axis lines=left,axis line style={-,line width=0.4pt},tick style={black,line width=0.4pt},tick align=outside,
  tick label style={font=\footnotesize},label style={font=\small},clip=false}}
\begin{axis}[squarecone,name=A,ymin=.1095,ymax=.1255,
  ytick={.112,.115,.118,.121,.124},yticklabels={$0.112$,$0.115$,$0.118$,$0.121$,$0.124$},
  scaled y ticks=false,ylabel={$P_2(1<2)$}]
  \addplot[line width=1pt,domain=0:1,samples=120]{Etwo(x)};
  \node[pt,inner sep=1.6pt] at (axis cs:0,.1125){};
  \node[anchor=west,inner sep=2pt] at (axis cs:.05,.1115){$d=0$: $\frac{9}{80}$};
  \node[Zpt,inner sep=2.2pt] at (axis cs:.5,.1190083){};
  \node[anchor=north west,inner sep=3pt,text=futureblue] at (axis cs:.5,.1190){$d=\frac12$: $\frac{72}{605}$};
  \node[lim] at (axis cs:1,.125){};
\end{axis}
\begin{axis}[squarecone,at={(A.south east)},xshift=1.62cm,anchor=south west,ymin=-1.6,ymax=7.6,
  ytick={0,2,4,6},ylabel={$10^5\,\Delta(d)$}]
  \addplot[black!60,line width=.4pt,domain=0:1,samples=2]{0};
  \addplot[line width=1pt,domain=0:1,samples=120]{Defect(x)};
  \node[pt,inner sep=1.6pt] at (axis cs:0,7.06845){};
  \node[anchor=west,inner sep=5pt] at (axis cs:.07,7.15){$d=0$};
  \node[pt,inner sep=1.6pt] (r) at (axis cs:.519904,0){};
  \draw[line width=.4pt] (r)--(axis cs:.66,2.3) node[anchor=south,inner sep=2pt,align=center]{only zero:\\ $d=0.51990\ldots$};
  \node[lim] at (axis cs:1,0){};
\end{axis}
\node at ($(A.south west)!.5!(A.south east)+(0,-1.45cm)$){(a) two points: the law varies};
\node at ($(A.south east)+(1.62cm+2.15cm,-1.45cm)$){(b) rank $2$: one zero};
\end{tikzpicture}
\caption{The cone over a square, for $e_d = (1,d,0)$ with $0 \le d < 1$. (a)~The probability $P_2(1<2)$ that the first of two uniform points of $I(0,e_d)$ is below the second. It varies with~$d$, and by Proposition~\ref{rem:rank} this proves Proposition~\ref{prop:square}(a). The vertical axis does not start at~$0$. (b)~The defect $\Delta(d)$ of~\eqref{eq:defect}, multiplied by $10^5$. It vanishes only at $d = 0.51990\ldots$, the only~$d$ for which factorization holds at rank~$2$. Up to affine bijections, the gray region of Figure~\ref{fig:lowest}(c) and the region of Figure~\ref{fig:lowest}(d) are the cases $d=0$ and $d = \frac12$. The curves are drawn from the exact formulas in the proof. Open circles: limits at $d = 1$, excluded because $e_1 \in \partial K$.}
\label{fig:defect}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:square}]
\emph{The volume.} Let $z = (t,x,y) \in \interior K$ and set $a = \max(\lvert x\rvert,\lvert y\rvert)$ and $b = \min(\lvert x\rvert,\lvert y\rvert)$. The section of $[0,z]$ at height $s$ is a rectangle with sides $\min(2s,2(t-s),t-a)$ and $\min(2s,2(t-s),t-b)$. By the symmetry $s \mapsto t-s$ and the substitution $\rho = 2s$ on the first half,
\begin{equation}\label{eq:Vsquare}
  V(z) = \int_0^t \min(\rho,t-a)\min(\rho,t-b)\dd\rho = \frac{(t-a)(t^2-b^2)}{2} - \frac{(t-a)^3}{6} .
\end{equation}

\emph{The expectations.} We first explain why ten exact values are enough. In~\eqref{eq:Vsquare} the number $b$ appears only through $b^2$. So $V(z)$ is a polynomial in $(t,x,y)$ on each of the regions bounded by the planes $x = \pm y$, and $V(e_d-z)$ is a polynomial in $(d,t,x,y)$ on each of the regions bounded by the planes $d-x = \pm y$. These four planes and the eight planes $t = \pm x$, $t = \pm y$, $1-t = \pm(d-x)$, $1-t = \pm y$ that bound $I(0,e_d)$ cut it into polytopes.

When $d$ varies, the planes keep their directions, and their constant terms are affine in~$d$. Consider four of the planes, three of which have independent normals. Either they have a common point for every $d$, or they have one for a single value of $d$ at most. This value is $-1$, $0$ or $1$ in all cases. So, for $0<d<1$, the point common to three planes with independent normals is affine in~$d$, and it stays on the same side of each other plane, or stays on it. Hence the polytopes keep the same combinatorial type, and their vertices are affine in~$d$. Number the vertices once and for all, and cut each polytope into tetrahedra by joining its first vertex to triangulations of the facets that do not contain it, obtained in the same way. These tetrahedra are never flat, and the labels of their vertices do not depend on~$d$.

Map a fixed tetrahedron affinely onto one of these. The coordinates $t,x,y$ become affine functions of~$d$, and the absolute value of the Jacobian is a polynomial in $d$ of degree at most~$3$, because the Jacobian does not vanish. So the integral over $I(0,e_d)$ of a function that is, on each polytope, a polynomial of degree at most $6$ in $(d,t,x,y)$ is a polynomial in $d$ of degree at most $6+3 = 9$ on $(0,1)$. This applies to the functions $1$, $V(e_d-z)$, $V(e_d-z)^2$ and $V(z)V(e_d-z)$, whose integrals are $V(e_d)$, $V(e_d)^2\,\EE[v_+(Z)]$, $V(e_d)^3\,\EE[v_+(Z)^2]$ and $V(e_d)^3\,\EE[v_-(Z)v_+(Z)]$.

Each of these is determined by its values at ten points. Exact integration, one variable after the other, at $d = \frac1{11},\dots,\frac{10}{11}$ gives
\begin{align*}
  6\,V(e_d) &= (1-d)(2+2d-d^2),\\
  160\,V(e_d)^2\,\EE[v_+(Z)] &= 2-5d^2+5d^4-2d^5,\\
  90720\,V(e_d)^3\,\EE[v_+(Z)^2] &= 109-414d^2+693d^4-189d^5-420d^6\\ &\qquad +234d^7-13d^9,\\
  181440\,V(e_d)^3\,\EE[v_-(Z)v_+(Z)] &= 25-90d^2+126d^4-105d^6+45d^7-d^9.
\end{align*}
These formulas also hold for $d = 0$, because the four integrals are continuous in $d$ on $[0,1)$. To see this, extend the four functions by zero outside $I(0,e_d)$ and integrate over the box $[0,1] \times [-1,1]^2$. They are bounded uniformly in~$d$, and when $d \to d_0$ they converge at every point outside the boundary of $I(0,e_{d_0})$, which has measure zero. The program \texttt{square\_cone.py}, archived with the Lean files, does these computations in rational arithmetic and lists the values of $d$ for which four of the planes have an accidental common point.

\emph{Rank~$2$.} It follows that
\[
  \Delta(d) = \frac{(1-d)^2\,Q(d)}{16800\,(2+2d-d^2)^5},
\]
where
\[
  Q(d) = 38+266d+221d^2-709d^3-1453d^4-895d^5+53d^6+254d^7+20d^8 .
\]
The coefficients of $Q$ change sign twice, so $Q$ has at most two positive zeros, by Descartes' rule of signs. Since $Q(0) = 38$, $Q(1) = -2205$ and $Q(d) \to +\infty$ as $d \to \infty$, exactly one of them is in $(0,1)$. It is $0.51990\ldots$, because $Q(0.5199)>0>Q(0.51991)$. This proves~(b).

\emph{Ranks $n \ge 4$.} Let $R$ be the order $1<2$. For $e = e_0$ we have $P_2(R) = \frac9{80}$, and for $e = e_{1/2}$ we have $P_2(R) = \frac{72}{605}$. So the random order of two points does not have the same law in all open intervals. By Corollary~\ref{cor:hom}, $K$ is not homogeneous, and Proposition~\ref{rem:rank} with $k = 2$ gives~(a).
\end{proof}

\paragraph{Comparison with Kaneko's simulation.}
For $e = e_0$ the formulas give
\[
  \EE[v_+] = \tfrac9{80}, \qquad \EE[v_+^2] = \tfrac{109}{3360}, \qquad \EE[v_-v_+] = \tfrac5{1344}, \qquad \Delta(0) = \tfrac{19}{268800} .
\]
Kaneko~\cite[eq.~(1) and Table~1]{Ka} measures the defect differently, by a ratio $F$ of probabilities of unlabeled orders on two and three points, equal to $1$ under factorization. The chain of two points has probability $2\,\EE[v_+]$, the chain of three points $6\,\EE[v_-v_+]$, and the order with one point below two incomparable points $3(\EE[v_+^2]-2\,\EE[v_-v_+])$. So, in our notation,
\[
  F = \frac{\EE[v_-v_+]\,(1-2\,\EE[v_+])}{\EE[v_+]\,(\EE[v_+^2]-2\,\EE[v_-v_+])} .
\]
For $e = e_0$ this is $\frac{775}{756}$, and $\ln F = 0.02482\ldots$ The point $e$ of the simulation is not stated in~\cite{Ka}. The simulated value $0.0249 \pm 0.0010$ agrees with $e = e_0$.

\section{Two questions}\label{sec:questions}
\begin{enumerate}
\item[(1)] Proposition~\ref{rem:rank} gives no bound for $k$. For a given dimension $m$, is there a number $k$ such that, for every nonhomogeneous cone $K$ in $\R^m$ and every $e \in \interior K$, factorization fails at every rank $n \ge 2k$?
\item[(2)] For the cone over a square, is there a point $e \in \interior K$ for which factorization holds at rank~$3$? It holds at rank~$1$ for every~$e$ and at rank~$2$ for some~$e$, and it fails at every rank $n \ge 4$.
\end{enumerate}

\section*{Use of AI tools}
The results, the proofs, the Lean formalization and the text were produced with an AI system (Claude Opus~5.6, Anthropic) under the direction and responsibility of the author. The proofs and the statements of the formalization were checked with a second AI system (ChatGPT, OpenAI), which suggested the example of Section~\ref{sec:square} and found that factorization at rank~$2$ can hold for it. These checks were made before the last revision of the text and before the formalization of Proposition~\ref{rem:rank}. The paper has not been reviewed by a human specialist.

\end{document}